\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tgtermes}
\usepackage{tgheros}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{xurl}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\usepackage{fancyvrb}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\Cl}{\mathrm{Cl}}

\title{Closed $c$-factorizations of the $m$-bonacci words}
\author{\begin{tabular}{c}Yufeng Liu\\ Hokkaido University\\ \texttt{yufengliu2025@gmail.com}\\ ORCID 0009-0006-8032-7848\end{tabular}}
\date{December 7, 2026}
\begin{document}
\maketitle
\begin{abstract}
We settle Problem~52 of Jahannia, Mohammad-noori, Rampersad and Stipulanti, \emph{Closed Ziv--Lempel factorization of the $m$-bonacci words}, Theoret. Comput. Sci.\ 918 (2022), 32--47, for every $m\ge2$. For $m\ge3$, the closed $c$-factorization and the ordinary $c$-factorization coincide under both readings of the earlier-occurrence condition. Their factors are $c_0=0$, $c_{2j-1}=j$ and $c_{2j}=U_j$ for $1\le j\le m-1$, and $c_i=r_{i-m+1}$ for $i\ge2m-1$, where $U_n$ is the $n$th palindromic prefix and $r_n=h_n^R$. Thus $|c_i|=|h_{i-m+1}|$ in that range, and the threshold is sharp because $|c_{2m-2}|=|h_{m-1}|-1$. For $m=2$, the two closed readings have different closed forms (Theorems~A and B), both different from the ordinary Fibonacci $c$-factorization. The results are formalized in Lean~4 and checked by the Lean kernel, in two separate developments rather than one uniform theorem.
\end{abstract}
\noindent\textbf{Keywords:} combinatorics on words; $m$-bonacci words; Fibonacci word; Crochemore $c$-factorization; closed words; formal verification.

\section{Introduction}
For $m\ge2$, let $\varphi_m$ be the morphism on $\{0,1,\ldots,m-1\}$ given by $\varphi_m(a)=0(a+1)$ for $a\le m-2$ and $\varphi_m(m-1)=0$. Put $h_n=\varphi_m^n(0)$ and let $h_\omega$ be the fixed point beginning with $0$. Problem~52 in \cite{jmrs22} reads as follows.
\begin{quote}
Let $c(h_\omega)=(c_0,c_1,c_2,\ldots)$ be the closed c-factorization of the $m$-bonacci word. For all $m\ge3$ and $n\ge 2m-1$, we conjecture that $|c_i|=|h_{i-m+1}^m|$.
\end{quote}
The condition uses $n$, while the conclusion uses $i$; we read it as $i\ge2m-1$, as in the formal statements below. The superscript $m$ in $h_{i-m+1}^m$ marks the $m$-bonacci parameter; we write $h_{i-m+1}$. The article defines closed words and closed z-factorizations but does not formally define closed c-factorization, so Section~\ref{sec:defs} fixes the definition used here.

The $m\ge3$ case first appeared in the companion note \cite{liuzenodo}, and the Fibonacci case in \cite{liuzenodofib}. This paper unifies the notation and combines both complete proofs. For $m\ge3$, our main result determines the entire factorization, not only its lengths.
\begin{theorem}\label{main}
Let $m\ge3$. Under either reading of occurrence, the closed c-factorization of $h_\omega$ coincides term by term with its ordinary c-factorization:
\[
 c_0=0,\qquad c_{2j-1}=j,\quad c_{2j}=U_j\quad(1\le j\le m-1),
 \qquad c_i=r_{i-m+1}\quad(i\ge2m-1),
\]
where $U_n$ and $r_n=h_n^R$ are defined in Section~\ref{sec:defs}. In particular $|c_i|=|h_{i-m+1}|$ for $i\ge2m-1$. The threshold cannot be lowered: $|c_{2m-2}|=|U_{m-1}|=|h_{m-1}|-1$.
\end{theorem}
The proof determines the ordinary factorization first, then proves that each of its factors is closed. A general reduction then forces the two factorizations to agree. Both step rules have unique solutions, so every closed c-factorization has the stated factors and lengths.

The remaining case $m=2$ is genuinely different (structurally, $U_{m-1}$ contains both $0$ and $1$ when $m\ge3$, blocking period-$1$ obstructions in Lemma~\ref{lem6}, whereas for $m=2$ one has $U_1=0$ and $r_4=01010010$ is not closed). Let $f=\varphi_2^\omega(0)$ be the Fibonacci word, let $F_1=F_2=1$ and $F_n=F_{n-1}+F_{n-2}$ for $n\ge3$, and let $r_n=h_n^R$ for $m=2$. In Theorems~\ref{thmA} and \ref{thmB}, $P_i$ denotes the start of $c_i$, so $c_i=f[P_i,P_{i+1})$ under the reading in question.
\begin{theorem}\label{thmA}
Let $f$ be the Fibonacci word. Under the overlap-allowed reading, the closed c-factorization has boundaries $0,1,2,3,6,11,16$ and, for $k\ge3$,
\[
P_{2k}=F_{2k+1}+F_{2k-1}-2,\qquad P_{2k+1}=P_{2k}+2F_{2k},
\]
with factors $c_{2k}=r_{2k-2}^2$ and $c_{2k+1}=r_{2k-2}r_{2k-3}$.
\end{theorem}
\begin{theorem}\label{thmB}
Under the no-overlap reading, the closed c-factorization has the same first seven boundaries and, for $k\ge3$,
\[
P_{2k}=F_{2k+1}+F_{2k-1}-2,\qquad P_{2k+1}=P_{2k}+F_{2k+1},
\]
with factors $c_{2k}=r_{2k-2}\,r_{2k-2}[0,F_{2k-1})$ and $c_{2k+1}=r_{2k-4}r_{2k-2}r_{2k-3}$.
\end{theorem}
The ordinary c-factorization of $f$, under either reading, has factor lengths $1,1,1,3,5,8,13,21,34,55,\ldots$, all of which are Fibonacci numbers. Thus, for $m=2$, each closed c-factorization differs from the ordinary one: the first difference is at the sixth factor, of length $5$ instead of $8$. The two closed readings also differ; at $k=3$ the even factors $r_4^2$ and $r_4\,r_4[0,F_5)$ have lengths $16$ and $13$, respectively.

\section{Definitions and notation}\label{sec:defs}
Words are finite unless called infinite. The empty word is $\varepsilon$ and $|w|$ is the length of $w$. For a nonempty word $w$, write $w^-$ for $w$ with its last letter removed, and write $w^R$ for the reversal of $w$. Positions in words are $0$-indexed: $w[i]$ is the letter at index $i$, $w[a,b)$ is the factor $w[a]\cdots w[b-1]$, and $w[a:]$ is the suffix starting at $a$. The notation $|w|_x$ denotes the number of occurrences of a letter or word $x$ in $w$.

A word $w$ is \emph{closed} if $|w|=1$, or if it has a nonempty border $x$ such that $x$ occurs exactly twice in $w$. This is the definition in \cite{jmrs22}. An \emph{occurrence} of $x$ at position $j$ in an infinite word $v$ means that $v[j,j+|x|)=x$. For an integer $n\ge0$, write $\bar n=n\bmod m$.

We use the following finite words throughout the paper:
\[
 U_0=\varepsilon,\qquad U_{n+1}=U_nr_n\quad(n\ge0),\qquad r_n=h_n^R.
\]
Thus $U_n=r_0r_1\cdots r_{n-1}$ is a palindrome and a prefix of $h_\omega$; these are the palindromic prefixes of Definition~14 and Lemma~15 of \cite{jmrs22}. We use the recursive definition, so no reference to the classification of closed prefixes is needed. For $m=2$, we also write $f=h_\omega$.

Let $P_i=|c_0\cdots c_{i-1}|$ be the start of $c_i$, with $P_0=0$ and $c_i=h_\omega[P_i,P_{i+1})$. The ordinary c-factorization \cite{mn11,jmrs19} takes $c_i$ to be the longest prefix of $h_\omega[P_i:]$ having an occurrence starting at some $j<P_i$; if no nonempty prefix has such an occurrence, $c_i$ is a single letter.

\begin{definition}\label{def:closedstep}
In the \emph{overlap-allowed reading}, a positive length $L$ is admissible at position $p$ if $h_\omega[p,p+L)$ is closed and occurs at some $j<p$. In the \emph{no-overlap reading}, the occurrence must additionally end by $p$, that is, $j+L\le p$. The closed c-step has length $L$ precisely when either
\begin{enumerate}
\item $L\ge1$ and $L$ is admissible, or
\item $L=1$ and no positive length is admissible,
\end{enumerate}
and every $L'>L$ is not admissible. The \emph{closed c-factorization} iterates this step from $P_0=0$. At $p=0$ no positive length is admissible, so the first factor is the single letter $0$ under either reading.
\end{definition}
This definition is obtained by adding closedness to the Crochemore rule. It matches the way \cite{jmrs22} obtains closed z-factorizations by requiring each z-factor to be closed and the convention for closed variants in \cite{js24}. Theorem~\ref{main} proves that for $m\ge3$ the ordinary factors happen all to be closed, so the alternative condition that the ordinary factors are closed gives the same result there, but not for $m=2$.

For the explicit computations in the Fibonacci case, we also use the following paper notation. For $p\ge0$, let $M(p)$ be the maximum positive length $L$ for which some $j<p$ satisfies $h_\omega[j,j+L)=h_\omega[p,p+L)$, and let $M_0(p)$ be the maximum positive length $L$ for which some $j$ with $j+L\le p$ satisfies the same equality. Each maximum is defined to be $0$ when its set is empty. For a suffix $s$ of $h_\omega$, write $\Cl(s)$ for the set of lengths $L\ge1$ such that $s[0,L)$ is closed. These are not additional mathematical hypotheses; they abbreviate the definitions above.

\section{The case $m\ge3$}\label{sec:m3}
\subsection{Preliminary lemmas}

\begin{lemma}\label{lem1}
For $m\ge3$:
\begin{enumerate}
\item $h_n=h_{n-1}\cdots h_0\,n$ for $1\le n\le m-1$, and $h_n=h_{n-1}\cdots h_{n-m}$ for $n\ge m$;
\item each $h_n$ begins with $0$, ends in $\bar n$, and, for $n\le m-1$, contains only letters at most $n$;
\item $(m-1)(m-1)$ is not a factor of $h_\omega$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first identity holds at $n=1$, since $h_1=01=h_0\,1$. Applying $\varphi_m$ to it, for $n+1\le m-1$,
$\varphi_m(h_{n-1}\cdots h_0\,n)=h_n\cdots h_1\,0(n+1)=h_n\cdots h_0(n+1)$.
For $n=m-1$, $\varphi_m(m-1)=0=h_0$, giving $h_m=h_{m-1}\cdots h_0$. For $n\ge m$, applying $\varphi_m$ to $h_{n-1}\cdots h_{n-m}$ gives $h_n\cdots h_{n-m+1}$. This proves (1), and (2) follows by induction. The letter $m-1$ occurs only as the second letter of $\varphi_m(m-2)=0(m-1)$, where it is preceded by $0$; this proves (3).
\end{proof}

\begin{lemma}\label{lem2}
For $n\ge0$:
\begin{enumerate}
\item $U_{n+1}=\varphi_m(U_n)0$;
\item $U_n$ is a palindrome;
\item $U_{n+1}=U_nr_n$, hence $U_n=r_0\cdots r_{n-1}$;
\item $U_{n+1}\bar n$ is a prefix of $h_\omega$;
\item if $0\le n\le m-1$, every letter of $U_n$ is at most $n-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), the base case is $U_1=0=\varphi_m(\varepsilon)0$. For any letter $b$, write $\varphi_m(b)=0s_b$ with $|s_b|\le1$. Writing $h_n=b_1\cdots b_s$, we have $h_{n+1}=0s_{b_1}\cdots0s_{b_s}$ and $r_{n+1}=h_{n+1}^R=s_{b_s}0\cdots s_{b_1}0$, whence $\varphi_m(r_n)0=0s_{b_s}0\cdots0s_{b_1}0=0r_{n+1}$. If $U_{n+1}=\varphi_m(U_n)0$, then by the definition $U_{n+1}=U_nr_n$,
\[
\varphi_m(U_{n+1})0=\varphi_m(U_n)\varphi_m(r_n)0=\varphi_m(U_n)0\,r_{n+1}=U_{n+1}r_{n+1}=U_{n+2}.
\]
For (2), the image $\varphi_m(w)0$ of a palindrome $w$ is a concatenation $0s_10s_2\cdots0s_k0$ in which every $s_i$ is one letter or empty, and the $s_i$ form a palindrome; induction with (1) applies.

For (3), $U_{n+1}=U_nr_n$ holds by definition, and iteration gives the product formula, read as an empty product for $n=0$.

For (4), (1) and $\varphi_m(h_\omega)=h_\omega$ show that every $U_n$ is a prefix of $h_\omega$; by (3), $U_{n+1}=U_nr_n$, whose first letter after $U_n$ is the last letter of $h_n$, namely $\bar n$.

For (5), use (3) and Lemma~\ref{lem1}(2); the claim is vacuous for $U_0=\varepsilon$.
\end{proof}

\begin{lemma}\label{lem3}
For every $k\ge1$, the word $\bar k\,h_{k-1}^-$ is not a factor of $U_{k}$.
\end{lemma}

\begin{proof}
For $k=1$ the letter $1$ is absent from $U_{1}=0$. For $k=2$ the letter $2$ is absent from $U_{2}=010$, since $m\ge3$.

Let $k\ge3$ and write $h_{k-2}=a_1\cdots a_r$ with $r\ge2$. Suppose that $\bar k\,h_{k-1}^-$ occurs in $U_{k}=\varphi_m(U_{k-1})0$. Under $\varphi_m$, every image begins with $0$ and contains exactly one $0$, so in $\varphi_m(U_{k-1})0$ every letter $0$ starts a block. The appended final $0$ is a sentinel that forms the last block on its own and does not belong to any $\varphi_m$-image. Hence the decomposition into blocks, sentinel included, is unique.

There are two cases. If $\bar k\ne0$, the matched letter $\bar k$ is not at position $0$, since $U_{k}$ begins with $0$; it is the second letter of a block $\varphi_m(\bar k-1)$; extending the match one position to the left recovers that whole block, and $\overline{k-1}=\bar k-1$. If $\bar k=0$, then, since $h_{k-2}$ begins with $0$ and $r\ge2$, $\varphi_m(h_{k-2})$ begins with $01$ and has length at least $3$, so $h_{k-1}^-=\varphi_m(h_{k-2})^-$ begins with $01$; so the matched letter $\bar k=0$ is followed by $0$ and is the whole block $\varphi_m(m-1)$, with $\overline{k-1}=m-1$. Thus the match begins at a block boundary in both cases.

After the first block, the matched suffix is $\varphi_m(h_{k-2})^-$.

If $a_r\ne m-1$, this suffix is $\varphi_m(a_1\cdots a_{r-1})0$, where the trailing $0$ is the block-initial $0$ of $\varphi_m(a_r)$ and marks the end of the preceding block. If $a_r=m-1$, the suffix is $\varphi_m(a_1\cdots a_{r-1})$. Here $a_{r-1}\ne m-1$ by Lemma~\ref{lem1}(3), so $\varphi_m(a_{r-1})$ ends in a nonzero letter and is already a complete block, closed on the right by the following block-initial $0$ or by the final sentinel. In both cases the remaining match is a concatenation of complete blocks, followed in the first case by one block-initial $0$, which may be the final sentinel. Uniqueness of the block decomposition gives an occurrence of $\overline{k-1}\,h_{k-2}^-$ in $U_{k-1}$, contradicting the induction hypothesis.
\end{proof}

\begin{corollary}\label{cor4}
The word $\bar k\,h_{k-1}$ is not a factor of $U_{k}$. Since $U_{k}$ is a palindrome, neither is $r_{k-1}\bar k$.
\end{corollary}

\subsection{The ordinary c-factorization}

\begin{theorem}\label{thm5}
For $m\ge3$, under either reading of occurrence, the ordinary c-factorization is
\[
 c_0=0,\qquad c_{2j-1}=j,\quad c_{2j}=U_{j}\quad(1\le j\le m-1),
 \qquad c_i=r_{i-m+1}\quad(i\ge2m-1).
\]
Moreover $c_0\cdots c_{2j}=U_{j+1}$ for $0\le j\le m-1$ and $c_0\cdots c_i=U_{i-m+2}$ for $i\ge2m-2$.
\end{theorem}

\begin{proof}
We induct on the index, maintaining the prefix identities. At the start $p=0$ the next letter is $0$, giving $c_0=0$ and prefix $U_{1}$.

Fresh-letter step. Let $1\le j\le m-1$ and $p=|U_{j}|$. The next letter is $\bar j=j$ by Lemma~\ref{lem2}(4), and $j$ does not occur in $U_{j}$ by Lemma~\ref{lem2}(5). Thus no nonempty prefix has an earlier occurrence and $c_{2j-1}=j$, with prefix $U_{j}j$.

Palindromic-prefix step. Let $1\le j\le m-1$ and $p=|U_{j}|+1$. Lemma~\ref{lem2}(2)--(3) and Lemma~\ref{lem1}(1) give $h_j=h_{j-1}\cdots h_0\,j=U_{j}j$, so $U_{j+1}=U_{j}j\,U_{j}$ and the remaining suffix begins with $U_{j}$, followed by $\overline{j+1}$. The prefix $U_{j}$ occurs at position $0$ and ends at $|U_{j}|=p-1<p$, so it is admissible in both readings. If the longer word $U_{j}\overline{j+1}$ occurred at $q<p$, the occurrence would cover the position $|U_{j}|$ of the letter $j$. But $U_{j}$ contains only letters at most $j-1$ by Lemma~\ref{lem2}(5), and $\overline{j+1}\in\{j+1,0\}$ is different from $j$ since $m\ge2$; contradiction. Hence $c_{2j}=U_{j}$ and the prefix becomes $U_{j+1}$.

General step. Let $i\ge2m-1$ and $k=i-m+2\ge m+1$. The current prefix is $U_{k-1}$ and $p=|U_{k-1}|$. By Lemma~\ref{lem2}(3) and (4), the remaining suffix begins with $r_{k-1}$, followed by $\bar k$. Since $k-1\ge m$, Lemma~\ref{lem1}(1) gives $r_{k-1}=r_{k-1-m}\cdots r_{k-2}$, a suffix of $U_{k-1}=r_{0}\cdots r_{k-2}$. Thus $r_{k-1}$ occurs at $|U_{k-1}|-|h_{k-1}|$ and ends at $p$, again admissible in both readings. If $r_{k-1}\bar k$ occurred at $q<p$, it would lie inside $[0,p+|h_{k-1}|)=[0,|U_{k}|)$, contradicting Corollary~\ref{cor4}. Hence $c_i=r_{k-1}=r_{i-m+1}$ and the prefix becomes $U_{k}=U_{i-m+2}$. This completes the induction.
\end{proof}

\subsection{Every ordinary factor is closed}
\begin{lemma}\label{lem6}
The words $U_{j}$ for $1\le j\le m-1$, and the words $h_t$ and $r_t$ for $t\ge m$, are closed.
\end{lemma}

\begin{proof}
If $j=1$, then $U_{1}=0$ is a single letter. For $j\ge2$, Lemma~\ref{lem2}(2)--(3) and Lemma~\ref{lem1}(1) give $r_{j-1}=h_{j-1}^R=(j-1)h_0^R\cdots h_{j-2}^R=(j-1)U_{j-1}$, so $U_{j}=U_{j-1}r_{j-1}=U_{j-1}(j-1)U_{j-1}$. The border $U_{j-1}$ is nonempty. Since $j-1$ is absent from $U_{j-1}$ by Lemma~\ref{lem2}(5), no occurrence of $U_{j-1}$ can cover the central letter, so the two border occurrences are the only ones. Thus $U_{j}$ is closed.

For the second claim, put $a_m=h_{m-2}\cdots h_0$ and, for $t\ge m+1$, $a_t=h_{t-2}\cdots h_{t-m}$. Lemma~\ref{lem1}(1) gives
\[
 h_m=a_m(m-1)a_m,\qquad h_t=a_t\,h_{t-1-m}\,a_t\quad(t\ge m+1),
 \qquad a_{t+1}=\varphi_m(a_t).
\]
We prove by induction on $t\ge m$ that $a_t^-$ occurs in $h_t$ exactly at positions $0$ and $|h_t|-|a_t|$.

For $t=m$, $a_m=U_{m-1}$ contains no $m-1$ by Lemma~\ref{lem2}(5), so an occurrence of $a_m^-$ cannot cover the central letter $m-1$ of $h_m$. Its possible starts are therefore $0$, $1$, $|a_m|+1$ and $|a_m|+2$. Starts $1$ and $|a_m|+2$, compared with the border occurrences at $0$ and $|a_m|+1$, would force $a_m$ to have period $1$, impossible because $U_{m-1}$ contains both $0$ and $1$ when $m\ge3$.

For the induction step, write $a_t=d_1\cdots d_r$. Since $a_{t+1}^-=\varphi_m(a_t)^-$ begins with $0$, each of its occurrences in $h_{t+1}=\varphi_m(h_t)$ begins at a block boundary. The argument of Lemma~\ref{lem3}, with $d_{r-1}d_r$ a factor of $h_\omega$ and hence $d_r=m-1$ implying $d_{r-1}\ne m-1$, shows that in both cases ($d_r\ne m-1$ and $d_r=m-1$) the occurrence pulls back to an occurrence of $a_t^-$ in $h_t$. Distinct occurrences correspond to distinct block indices, so the induction hypothesis gives at most two occurrences of $a_{t+1}^-$. Both positions $0$ and $|h_{t+1}|-|a_{t+1}|$ are occurrences because $a_{t+1}$ is a border of $h_{t+1}$, and these two occurrences are distinct. This proves the claim for $a_{t+1}^-$.

Every occurrence of $a_t$ is an occurrence of $a_t^-$, and the two border occurrences are distinct, so $|h_t|_{a_t}=2$ and $h_t$ is closed. Reversal preserves borders and occurrence counts, so $r_t$ is closed as well.
\end{proof}

\subsection{Reduction and proof of the main theorem}

\begin{lemma}\label{lem7}
If every factor of the ordinary c-factorization is closed, then the closed c-factorization and the ordinary c-factorization agree term by term, under either reading of occurrence.
\end{lemma}

\begin{proof}
Induct on the index. The two factorizations have the same start, hence the same remaining suffix. At a fixed start, let $O$ be the set of positive lengths $L$ for which the prefix of length $L$ has an earlier occurrence. If $L$ belongs to $O$, then every $L'$ with $1\le L'\le L$ also belongs to $O$, witnessed by the same earlier position. Hence $O$ is either empty or $\{1,\ldots,\ell\}$ for some $\ell\ge1$. If $O$ is empty, both rules choose a single letter. Otherwise the ordinary rule chooses length $\ell$, which is closed by hypothesis, so the longest closed length in $O$ is also $\ell$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{lem6} covers every factor in Theorem~\ref{thm5}: for $j\le m-1$ the factor $U_{j}$ is closed, and for $i\ge2m-1$ the factor $r_{i-m+1}$ is closed because $i-m+1\ge m$. Lemma~\ref{lem7} gives the equality of the two factorizations. Finally, Lemma~\ref{lem1}(1) gives
\[
 |U_{m-1}|=\sum_{j=0}^{m-2}|h_j|=|h_{m-1}|-1,
\]
so $|c_{2m-2}|=|U_{m-1}|=|h_{m-1}|-1$. This proves the sharpness claim and the theorem.
\end{proof}

\section{The Fibonacci case $m=2$}\label{sec:fib}
\subsection{Fibonacci notation and basic lemmas}
From here to the end of Section~\ref{sec:fib}, the $m$-bonacci parameter is $2$: $\varphi=\varphi_2$ satisfies $\varphi(0)=01$, $\varphi(1)=0$, $f=\varphi^\omega(0)$, $h_n=\varphi^n(0)$. Let $r_n=h_n^R$. Then $r_0=0$, $r_1=10$, $r_n=r_{n-2}r_{n-1}$ ($n\ge2$), $|r_n|=F_{n+2}$, and $r_n$ begins with $n\bmod 2$. Put $U_0=\varepsilon$, $U_{n+1}=U_nr_n$, so $|U_n|=F_{n+3}-2$ and $f=r_0r_1r_2\cdots$. Let $\psi(0)=010$, $\psi(1)=10$. Since $\psi(w^R)=(\varphi^2(w))^R$, $\psi(r_n)=r_{n+2}$; hence $f=r_0r_1\psi(f)=U_2\psi(f)$. Within Section~\ref{sec:fib}, $m\ge1$ now denotes a block level, and iterating gives $f=U_{2m}\psi^m(f)$ with $\psi^m(0)=r_{2m}$ and $\psi^m(1)=r_{2m-1}$. Put $x_m=r_{2m}$, $y_m=r_{2m-1}$, $X_m=F_{2m+2}$, $Y_m=F_{2m+1}$. From $f=U_{2m}\psi^m(f)$,
\[
f=U_{2m}B_0B_1B_2\cdots,\qquad B_i=x_m\ (f[i]=0)\text{ or }y_m\ (f[i]=1),
\]
with block starts $b_0=|U_{2m}|$, $b_{i+1}=b_i+|B_i|$. Since $f$ has no factor $11$, every $y$-block is flanked by $x$-blocks, and $B_0=x_m$. For every suffix $s$ of $f$ and $\ell\ge1$, let $\mathrm{ret}_s(\ell)$ be the least $i\ge1$ with $s[i,i+\ell)=s[0,\ell)$. This minimum exists because every suffix of $f$ is uniformly recurrent.
\begin{lemma}[Primitive]\label{primitive}
$r_n$ is primitive. For $n\ge2$ its least period is $F_{n+1}$.
\end{lemma}
\begin{proof}
For $n=0,1$, primitivity is immediate from $r_0=0$ and $r_1=10$. For $n\ge2$, the letter counts $|r_n|_0=F_{n+1}$ and $|r_n|_1=F_n$ are coprime, so a power $r_n=u^e$, $e\ge2$, is impossible. Also $h_n=h_{n-1}h_{n-2}$ with $h_{n-2}$ a prefix of $h_{n-1}$, so $h_n$ and $r_n$ have period $F_{n+1}$. The cases $n=2,3$ are direct. Let $n\ge4$, $q=F_{n+1}$, and suppose $r_n$ has period $p<q$. If $p\le F_n$, then $p+q-\gcd(p,q)\le F_n+F_{n+1}-1<F_{n+2}=|r_n|$, so the Fine--Wilf theorem \cite{lothaire} gives period $d=\gcd(p,q)$ with $d\mid q$, $d<q$. The length-$q$ prefix of $r_n$ is conjugate to its suffix $r_{n-1}$; period $d\mid q$ makes that prefix a true power, contradicting primitivity of $r_{n-1}$. If $F_n<p<q$, $r_n$ has a border $b$ of length $F_{n+2}-p\in(F_n,F_{n+1})$, and also the border $r_{n-2}$ of length $F_n$; a short border is a border of a long border, so $b$ has period $|b|-F_n<F_{n-1}$. Since $r_{n-2}$ prefixes $b$, it has period $<F_{n-1}$, contradicting the induction hypothesis.
\end{proof}
\begin{lemma}[Overlap gives a period]\label{overlap}
If $x$ occurs in a word at positions $j<j'$ with $j'-j<|x|$, then $j'-j$ is a period of $x$.
\end{lemma}
\begin{lemma}[Suffix inheritance]\label{suffix}
$x_my_m$ ends in $x_m$.
\end{lemma}
\begin{proof}
For $m=1$, $x_1y_1=01010$ ends in $x_1=010$. For $m\ge2$, $x_m=r_{2m-2}r_{2m-1}$ and $y_m=r_{2m-1}=r_{2m-3}r_{2m-2}$ ends in $r_{2m-2}$, so the length-$X_m$ suffix of $x_my_m$ is $r_{2m-2}r_{2m-1}=x_m$.
\end{proof}
\begin{lemma}[Closed prefixes via returns]\label{closedreturn}
For every suffix $s$ of $f$ and $L\ge2$, $s[0,L)$ is closed iff $L=\ell+\mathrm{ret}_s(\ell)$ for some $\ell\ge1$. Moreover $\mathrm{ret}_s$ is nondecreasing.
\end{lemma}
\begin{proof}
If $L=\ell+\mathrm{ret}_s(\ell)$, then $u=s[0,\ell)$ occurs in $s[0,L)$ at $0$ and at $L-\ell$ (as a suffix) and nowhere between, so it is a border occurring exactly twice. Conversely such a border makes $L-\ell$ the first return. Monotonicity: a return of a long prefix is a return of its short prefix.
\end{proof}
\subsection{Occurrence positions}
\begin{theorem}[Occurrence theorem]\label{occ}
Let $m\ge1$. The starts of occurrences of $x_m$ in $f$ are exactly $\pi_m:=|U_{2m-2}|=F_{2m+1}-2$, each start $b_i$ of an $x$-block ($f[i]=0$), and each $b_i+Y_m$ for an $x$-block followed by a $y$-block ($f[i]=0$, $f[i+1]=1$).
\end{theorem}
\begin{proof}
Existence: $U_{2m}=U_{2m-2}r_{2m-2}r_{2m-1}=U_{2m-2}x_m$, giving $\pi_m$. At $b_i+Y_m$, Lemma~\ref{suffix} identifies $f[b_i,b_i+X_m+Y_m)=x_my_m$ with suffix $x_m$. Completeness: consecutive listed values differ by at most $X_m$ ($\pi_m\to b_0$ gives $|U_{2m}|-|U_{2m-2}|=F_{2m}+F_{2m+1}=X_m$; $x$ then $x$ gives $X_m$; $x$ then $y$ gives $Y_m$ then $X_m$). If $o_1<j<o_2$ are consecutive listed values, $j-o_1$ and $o_2-j$ are periods of $x_m$ by Lemma~\ref{overlap}, hence at least $Y_m$ by Lemma~\ref{primitive} ($2m\ge2$), so $o_2-o_1\ge2Y_m>X_m$, contradiction. If $j<\pi_m$, then $\pi_m-j\le\pi_m<Y_m$ is a period, contradiction. The listed set is unbounded, so every occurrence start $j\ge\pi_m$ of $x_m$ is listed.
\end{proof}
\begin{corollary}[Continuing context]\label{context}
$f[\pi_m:]=x_mB_0B_1B_2\cdots$; $f[b_i:]=B_iB_{i+1}\cdots$; $f[b_i+Y_m:]=x_mB_{i+2}B_{i+3}\cdots$ when $f[i]=0$, $f[i+1]=1$. Since $x_m$ starts with $0$ and $y_m$ with $1$, when two block sequences first differ at a block, their longest common prefix is exactly the concatenation of the blocks before that difference; they have no common letters from the differing blocks onward.
\end{corollary}
\begin{lemma}[C-step]\label{cstep}
\emph{Earlier} and \emph{EarlierNO} are downward closed: for $L\ge1$, $\emph{Earlier}(p,L)\iff L\le M(p)$ and $\emph{EarlierNO}(p,L)\iff L\le M_0(p)$. Hence the c-step length at $p$ is $1$ if $M(p)=0$ (resp.\ $M_0(p)=0$), and otherwise it is $\max(\mathrm{Cl}(f[p:])\cap[1,M(p)])$ (resp.\ with $M_0(p)$ in place of $M(p)$). In either case the length is unique.
\end{lemma}
\subsection{The three boundary families}
Fix $k\ge3$ at level $m=k-1$: $x=r_{2k-2}$, $y=r_{2k-3}$, $X=F_{2k}$, $Y=F_{2k-1}$, $Z=X-Y=F_{2k-2}$, $z=r_{2k-4}$, $v=r_{2k-5}$, $V=F_{2k-3}=Y-Z$. The first ten letters of $f$, $0100101001$, give $B_0\cdots B_9=xyxxyxyxxy$ and $b_1=b_0+X$, $b_2=b_1+Y$, $b_3=b_2+X$, $b_4=b_3+X$, $b_5=b_4+Y$, with $b_0=|U_{2k-2}|=F_{2k+1}-2$. Put $p_k:=F_{2k+1}+F_{2k-1}-2=b_0+Y$; $|U_{2k}|=F_{2k+3}-2=b_3=p_k+2X$; $p'_k:=p_k+X+Y=b_2+Y$. By Theorem~\ref{occ} the occurrences of $x$ in $[0,b_5]$ are $\pi=b_0-X$, $b_0$, $b_0+Y$, $b_2$, $b_3$, $b_3+Y$, $b_5$, with block-letter sequences from Corollary~\ref{context} ($\pi$: $x|xyxxy\cdots$; $b_0$: $xyxxyx\cdots$; $b_0+Y$: $x|xxyxy\cdots$; $b_2$: $xxyxyxx\cdots$; $b_3$: $xyxyxxy\cdots$; $b_3+Y$: $x|xyxx\cdots$). Common-prefix lengths of block sequences are sums of block lengths before the first differing block letters.
Auxiliary identities. (E1) $x[Y:]=z$, since $x=r_{2k-4}r_{2k-3}$ and $r_{2k-3}$ ends in $r_{2k-4}$. (E2) $zv$ ends in $z$ by Lemma~\ref{suffix} with $m=k-2\ge1$, so $x=zvz$ has length-$2Z$ suffix $zz$, i.e.\ $x[V:]=zz$. (E3) At level $k-2$, $x=\psi^{k-2}(010)=zvz$ and $y=\psi^{k-2}(10)=vz$.
\subsection{Even boundary $p_k$}
$s=f[p_k:]$ has block sequence $xxxyxyxxy\cdots$, since $f[p_k,b_2)=x$ is followed by $B_2B_3\cdots$.
\emph{$M(p_k)=2X$.} Prefixes of length $\le X$ are covered by the witness $2X$ below. A length $L>X$ prior occurrence starts with $x$, hence at an occurrence $j<p_k$; only $\pi$ and $b_0$ qualify. Their common prefixes with $s$ are $2X$ (with $\pi$: $xx$ then $x\ne y$) and $X$ (with $b_0$: $x$ then $x\ne y$).
\emph{$M_0(p_k)=X+Y$.} For $L>X$, $j\in\{\pi,b_0\}$; $b_0+L\le p_k=b_0+Y$ is impossible; $\pi+L\le p_k\iff L\le X+Y$, and the common prefix at $\pi$ is $2X\ge X+Y$.
\emph{$2X\in\mathrm{Cl}(s)$.} $A_k=x^2$ has border $x$, primitive by Lemma~\ref{primitive}, hence occurring in $x^2$ only at $0$ and $X$.
\emph{$X+Y\in\mathrm{Cl}(s)$.} Let $C_k=f[p_k,p_k+X+Y)$. By (E3), $p_k=b_0+Z+V$ is a level-$(k-2)$ block boundary with block sequence $z,v,z,z,v$ (total $3Z+2V=X+Y$), and $C_k=zvzzv$ with $Q:=x[0,Y)=zv$ as prefix and suffix (suffix starting at $X=2Z+V$). Since $f[p_k,p_k+X)=x=zvz$ and $Q=x[0,Y)=zv$, we have $C_k=x\,x[0,Y)=r_{2k-2}\,r_{2k-2}[0,F_{2k-1})$ (and in Subsection~4.6, $D_k=zxy=r_{2k-4}r_{2k-2}r_{2k-3}$). By Theorem~\ref{occ} at level $k-2$, the $z$-occurrences in $C_k$ starting at $\le X$ are $0,V,Z+V,2Z+V$. An occurrence of $Q=zv$ at $i$ requires $v$ at $i+Z$ (first letter $1$); for $i=V$ and $i=Z+V$, $i+Z$ is a $z$-block (first letter $0$). The next $z$-occurrence $2Z+2V=X+V>X$ does not fit $Q$. Hence $Q$ occurs exactly at $0$ and $X$.
\emph{Conclusion:} overlap-allowed, $\max(\mathrm{Cl}\cap[1,2X])=2X$, factor $A_k=x^2$; no-overlap, $\max(\mathrm{Cl}\cap[1,X+Y])=X+Y$, factor $C_k$.
\subsection{Odd boundary $|U_{2k}|=b_3$ (overlap allowed)}
$t=f[b_3:]$, block sequence $xyxyxxy\cdots$.
\emph{$M(b_3)=2X+Y=F_{2k+2}$.} Length $L>X$ prior occurrences start at $\pi$, $b_0$, $b_0+Y$ or $b_2$, with common prefixes $X$, $2X+Y$, $X$, $X$ (with $b_0$: $xyx$ then $x\ne y$).
\emph{$\mathrm{ret}_t(X)=Y$}, since the $x$-occurrences in $t$ are $0,Y,X+Y,\cdots$.
\emph{$\mathrm{ret}_t(\ell)=X+Y$ for $X<\ell\le2X+Y$.} For $\ell>X$ the return is at an $x$-occurrence; at $i=Y$ we would need $t[Y+X]=t[X]$, but the former is the first letter of $B_5=x$ ($0$) and the latter of $y$ ($1$); at $i=X+Y$ the block sequences agree for $2X+Y$.
\emph{$\mathrm{Cl}(t)\cap(X+Y,2X+Y]=\emptyset$.} If $L=\ell+\mathrm{ret}_t(\ell)$ with $\ell\le X$, then $\mathrm{ret}_t(\ell)\le Y$ by Lemma~\ref{closedreturn}, so $L\le X+Y$; if $\ell>X$, then $\mathrm{ret}_t(\ell)\ge\mathrm{ret}_t(X+1)=X+Y$ by monotonicity, so $L\ge2X+Y+1$. Also $X+Y=X+\mathrm{ret}_t(X)\in\mathrm{Cl}(t)$.
\emph{Conclusion:} factor $t[0,X+Y)=xy$; next boundary $b_3+X+Y=b_5=p_{k+1}$ (at level $k$, $Y'=F_{2k+1}=X+Y$).
\subsection{Odd boundary $p'_k=b_2+Y$ (no overlap)}
By (E1), $p'_k$ is a level-$(k-2)$ block boundary and $s':=f[p'_k:]=z\,xyxyxxy\cdots$.
\emph{$M_0(p'_k)=2X+Y=F_{2k+2}$.} A length $L>Z+X$ occurrence $j$ requires $j+Z$ an occurrence of $x$ with $j+Z<p'_k+Z=b_3$, i.e.\ $j+Z\in\{\pi,b_0,b_0+Y,b_2\}$. Comparing the block sequence after $x$ ($yxyxx$ in the target) with $\pi,b_0+Y,b_2$ gives $L\le Z+X$. After $b_0$, $f[b_0+X:]=B_1B_2B_3\cdots=yxx\cdots$; after $b_3$, $f[b_3+X:]=B_4B_5B_6\cdots=yxy\cdots$; common prefix $Y+X$. Hence $L\le Z+X+Y+X=Z+2X+Y$, and $j+L\le p'_k$ forces $L\le p'_k-b_0+Z=X+2Y+Z=2X+Y$. Conversely at $j=b_0-Z$, $f[b_0-Z,b_0)=z$ (since $U_{2k-2}$ ends in $r_{2k-3}=vz$) and $f[b_0:]=xyxx\cdots$, the common prefix with $z|xyxy\cdots$ is $Z+2X+Y\ge2X+Y$, and $j+(2X+Y)=p'_k$.
\emph{$2X\in\mathrm{Cl}(s')$.} $D_k=s'[0,2X)=zxy$. By (E2), $D_k[Y:]=x[V:]y=zzvz=zx$, so $\beta=zx$ is a border. An occurrence of $\beta$ at $i$ requires $p'_k+i+Z=b_3+i$ to be an occurrence of $x$; in $[b_3,b_3+Y]$ the only such positions are $b_3$ and $b_3+Y$, so $\beta$ occurs exactly at $0$ and $Y$.
\emph{$\mathrm{Cl}(s')\cap(2X,2X+Y]=\emptyset$.} The preceding paragraph gives $s'[Y,Y+Z+X)=zx=s'[0,Z+X)$ with no earlier return, so $\mathrm{ret}_{s'}(Z+X)=Y$. For $\ell>Z+X$, a return $i$ of $s'[0,\ell)$ is a return of $zx$, so $b_3+i$ is an occurrence of $x$: $i=Y$ fails ($s'[Y+Z+X]$ is the first letter of $B_5=x$, $0$; $s'[Z+X]$ that of $y$, $1$), and the next is $i=X+Y$. Hence $\ell>Z+X$ gives $\ell+\mathrm{ret}_{s'}\ge Z+X+1+X+Y=3X+1>2X+Y$, and $\ell\le Z+X$ gives $\le Z+X+Y=2X$.
\emph{Conclusion:} factor $D_k$; next boundary $p'_k+2X=p_k+3X+Y=p_{k+1}$.
\subsection{Proof of Theorems~\ref{thmA} and \ref{thmB}}
\begin{proof}[Proof of Theorems~\ref{thmA} and~\ref{thmB}]
The first six factors are computed directly from the definition. The values of $M$, $M_0$ and the selected lengths are
\[
\begin{array}{c|cc|cc}
p&M(p)&M_0(p)&L\ (\mathrm{overlap})&L\ (\mathrm{no\ overlap})\\\hline
0&0&0&1&1\\
1&0&0&1&1\\
2&1&1&1&1\\
3&3&3&3&3\\
6&5&5&5&5\\
11&8&8&5&5
\end{array}
\]
Thus $P_6=16=p_3$. Induction on $k$ applies the two-step analysis of Section~\ref{sec:fib}: from $p_k$ the even step gives $A_k$ (overlap) or $C_k$ (no overlap), landing at $b_3$ or $p'_k$, and the odd step gives $xy$ (overlap) or $D_k$ (no overlap), landing at $p_{k+1}$.
\end{proof}
\begin{remark}
\sloppy The ordinary c-factorization of $f$ has Fibonacci factor lengths $1,1,1,3,5,8,13,21,34,55,\ldots$ under the overlap-allowed reading; see \cite{mn11}. The same factors occur under the no-overlap reading. Indeed, put $q_i=|U_i|$. For $i\ge2$, the factor $r_i$ occurs at $q_{i-2}$ (since $r_{i-2}r_{i-1}=r_i$) and again at $q_i=q_{i-2}+|r_i|$, so the occurrence at $q_{i-2}$ does not overlap the factor at $q_i$; the first three factors are checked directly. Since no-overlap admissibility implies overlap admissibility, these factors are maximal under both readings. The closed z-factorization is different again, with singular-word lengths $1,1,2,3,5,8,13,\ldots$ in \cite{jmrs22}.
\end{remark}
\section{Numerical verification}\label{sec:numeric}
The symbolic proofs are complete. As an independent non-proof check, we enumerated the closed and ordinary factorizations on the $121393$-letter prefix of the Fibonacci word, using the definitions in Section~\ref{sec:defs}: Earlier and EarlierNO by exhaustive search over earlier starts, and closedness by the occurrence definition. Each closed reading produced $24$ complete factors, ending at position $103680$; the remaining $17713$ letters do not determine the next factor. Every factor agreed with the prefix of Theorems~\ref{thmA} and \ref{thmB}. The larger $317811$-letter checks reported in the companion notes additionally give $26$ complete factors, ending at $271441$, with $46370$ letters left. The first closed lengths were
\[
1,1,1,3,5,5,16,13,42,34,110,89,288,233,\ldots
\]
under overlap allowed and
\[
1,1,1,3,5,5,13,16,34,42,89,110,233,288,\ldots
\]
under no overlap. The two ordinary factorizations agreed and began $1,1,1,3,5,8,13,21,34,55,\ldots$.

For $m=3,4,5,6$, the corresponding checks compared both closed readings and both ordinary readings with the explicit formula of Theorem~\ref{main} on bounded prefixes (respectively $66012$, $76424$, $52656$ and $59448$ letters), including the fresh-letter, palindromic-prefix and general steps and the sharpness equality at $c_{2m-2}$. For the Fibonacci block argument, the values of $M$, $M_0$, the identities (E1)--(E3), the four displayed factor words, closedness and maximality were checked for $k=3,\ldots,12$. The occurrence sets in Theorem~\ref{occ} were checked for block levels $2,3,4$ on a finite window containing the displayed list. Nothing in the proofs depends on these computations.

\section{Formalization}\label{sec:formal}
The formalization uses Lean~4 \cite{lean} and Mathlib \cite{mathlib}, toolchain and tag \texttt{v4.36.0}, in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. There are two commits: \texttt{bc7dcab} for the $m\ge3$ development and \texttt{5f456b1} for the Fibonacci development. The relevant shared definitions in \path{Proofs/MBonacciClosedC_Basic.lean} are unchanged between these commits. The paper notation $M$, $M_0$, $\Cl$ and $\mathrm{ret}_s$ is not defined in Lean; the Lean development uses the step predicates directly.

\subsection{The $m\ge3$ development}
The following modules occur at commit \texttt{bc7dcab}.
\begin{center}
\footnotesize
\begin{tabular}{@{}p{0.34\linewidth}p{0.60\linewidth}@{}}
Mathematical content & Lean module \\ \hline
$\varphi_m$, $h_n$, $h_\omega$, factors, occurrences and closed words & \path{Proofs/MBonacciClosedC_Basic.lean} \\
Substitution and letter bounds for $h_n$ & \path{Proofs/MBonacciClosedC_Words.lean} \\
Palindromes $U$, product formula and last letters of $h_n$ & \path{Proofs/MBonacciClosedC_U.lean}, \path{Proofs/MBonacciClosedC_Closed.lean} \\
Unique block decomposition under $\varphi_m$ & \path{Proofs/MBonacciClosedC_Desubst.lean} \\
The non-occurrence result for $\bar k\,h_{k-1}^-$ & \path{Proofs/MBonacciClosedC_Lstar.lean} \\
Closedness of $U_{j}$ and $h_t^R$; occurrence counting & \path{Proofs/MBonacciClosedC_Closed.lean} \\
Explicit boundaries, steps, reduction and main theorems & \path{Proofs/MBonacciClosedC.lean} \\
\end{tabular}
\end{center}
The Lean word \path{U m n} is the paper's $U_n$. The formal statement uses boundaries $P_i$ and records an earlier occurrence by $\exists j<p$, so this development formalizes the overlap-allowed reading. The equality under no overlap is proved in this paper because the same non-overlapping witnesses are used; there is no separate Lean theorem for that reading in this development.

The following definitions are from \path{Proofs/MBonacciClosedC_Basic.lean}; long lines are wrapped for display.
\begin{Verbatim}[fontsize=\footnotesize]
def IsClosed (w : List Nat) : Prop :=
  w.length = 1 \/ exists x : List Nat,
    x != [] /\ x <+: w /\ x <:+ w /\ occ x w = 2

def Earlier (m p L : Nat) : Prop :=
  exists j < p, fac m j L = fac m p L

def CStep (m p L : Nat) : Prop :=
  0 < L /\ (Earlier m p L \/ (L = 1 /\ not Earlier m p 1)) /\
    not Earlier m p (L + 1)

def ClosedCStep (m p L : Nat) : Prop :=
  0 < L /\ ((Earlier m p L /\ IsClosed (fac m p L)) \/
    (L = 1 /\ forall L', 0 < L' ->
      not (Earlier m p L' /\ IsClosed (fac m p L')))) /\
    forall L', L < L' ->
      not (Earlier m p L' /\ IsClosed (fac m p L'))

def IsCFact (m : Nat) (P : Nat -> Nat) : Prop :=
  P 0 = 0 /\ forall i, P i < P (i + 1) /\
    CStep m (P i) (P (i + 1) - P i)

def IsClosedCFact (m : Nat) (P : Nat -> Nat) : Prop :=
  P 0 = 0 /\ forall i, P i < P (i + 1) /\
    ClosedCStep m (P i) (P (i + 1) - P i)
\end{Verbatim}
For $i\ge2m-1$, \path{Pexp m i} is $(U\,m\,(i-m+1)).length$, the start $P_i$ of factor $i$. The length of that factor is
\[
 |U_{i-m+2}|-|U_{i-m+1}|=|h_{i-m+1}|.
\]
The internal step theorems \path{step_new}, \path{step_pal} and \path{step_gen} identify the factors $j$, $U_j$ and $r_{i-m+1}$. There is no separate top-level theorem exporting the whole displayed factor sequence. The four main theorems in \path{Proofs/MBonacciClosedC.lean} are
\begin{Verbatim}[fontsize=\footnotesize]
theorem problem52_exists (m : Nat) (hm : 3 <= m) :
    exists P, IsClosedCFact m P

theorem problem52 (m : Nat) (hm : 3 <= m) (P : Nat -> Nat)
    (hP : IsClosedCFact m P) (i : Nat) (hi : 2 * m - 1 <= i) :
    P (i + 1) - P i = (h m (i - m + 1)).length

theorem closed_eq_ordinary (m : Nat) (hm : 3 <= m) (P : Nat -> Nat) :
    IsClosedCFact m P <-> IsCFact m P

theorem problem52_sharp (m : Nat) (hm : 3 <= m) (P : Nat -> Nat)
    (hP : IsClosedCFact m P) :
    P (2 * m - 1) - P (2 * m - 2) + 1 = (h m (m - 1)).length
\end{Verbatim}
The formal proof of \path{problem52} rewrites an arbitrary closed c-factorization to \path{Pexp}; \path{closed_eq_ordinary} uses uniqueness of both step predicates.

\subsection{The Fibonacci development}
At commit \texttt{5f456b1}, the shared basic definitions are supplemented by \path{Proofs/FibClosedC_Defs.lean} for the no-overlap predicates. The other modules are
\begin{center}
\footnotesize
\begin{tabular}{@{}p{0.34\linewidth}p{0.60\linewidth}@{}}
Mathematical content & Lean module \\ \hline
Words and block decomposition & \path{Proofs/FibClosedC_Words.lean} \\
Primitivity, period, overlap and suffix lemmas & \path{Proofs/FibClosedC_Period.lean} \\
Occurrence classification and contexts & \path{Proofs/FibClosedC_Occ.lean} \\
Closed-prefix returns and step construction & \path{Proofs/FibClosedC_Frame.lean} \\
Maximality at the boundary families & \path{Proofs/FibClosedC_Steps.lean} \\
Boundary formulas and uniqueness & \path{Proofs/FibClosedC.lean} \\
\end{tabular}
\end{center}
The no-overlap occurrence predicate is
\begin{Verbatim}[fontsize=\footnotesize]
def EarlierNO (m p L : Nat) : Prop :=
  exists j, j + L <= p /\ fac m j L = fac m p L
\end{Verbatim}
The boundary functions and top-level uniqueness theorems are
\begin{Verbatim}[fontsize=\footnotesize]
def PA (i : Nat) : Nat :=
  if i < 7 then [0, 1, 2, 3, 6, 11, 16].getD i 0
  else if i % 2 = 0 then Nat.fib (i + 1) + Nat.fib (i - 1) - 2
  else Nat.fib (i + 1) + Nat.fib i - 2

def PB (i : Nat) : Nat :=
  if i < 7 then [0, 1, 2, 3, 6, 11, 16].getD i 0
  else if i % 2 = 0 then Nat.fib (i + 1) + Nat.fib (i - 1) - 2
  else 2 * Nat.fib (i - 1) + 3 * Nat.fib (i - 2) - 2

theorem thmA (P : Nat -> Nat) : IsClosedCFact 2 P <-> P = PA

theorem thmB (P : Nat -> Nat) : IsClosedCFactNO 2 P <-> P = PB
\end{Verbatim}
Thus the top-level Fibonacci theorems state boundary formulas and uniqueness, not separate factor-word equalities. The factor identities in Theorems~\ref{thmA} and \ref{thmB} are established inside the step proofs in \path{Proofs/FibClosedC_Steps.lean}. The base cases use \path{decide} on the first $34$ letters; the induction from $P_6=16=p_3$ onward is formal.

\subsection{Verification status and limits}
The build commands are
\begin{Verbatim}[fontsize=\footnotesize]
lake build Proofs.MBonacciClosedC
lake build Proofs.FibClosedC
\end{Verbatim}
The audit files \path{Proofs/Check/MBonacciClosedC.lean} and \path{Proofs/Check/FibClosedC.lean} print the axioms of the four $m\ge3$ main theorems and of \path{thmA}, \path{thmB} and the occurrence theorem, respectively. The kernel audits report only \path{propext}, \path{Classical.choice} and \path{Quot.sound}. The relevant sources contain no \path{sorry}, \path{admit}, custom axiom or \path{native_decide}. These are checks of the cited commits and their recorded audits, not a new Lean build performed while preparing this manuscript.

There is deliberately no single Lean theorem that treats all $m\ge2$ at once. The $m\ge3$ development proves the length and ordinary/closed equivalence statements for an arbitrary $m\ge3$, whereas the Fibonacci development proves the two separate boundary classifications with a different proof method. The statements and proof methods are therefore reported separately, and no uniform theorem is claimed.

\section*{Acknowledgments}
This paper and the accompanying Lean formalization were produced with the assistance of Claude (Anthropic), an AI system, under the author's direction. The main results are formalized in Lean~4; the corresponding theorems and their dependencies have been checked by the Lean kernel.

\end{document}